\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[Primitive Heron triangles with a common perimeter and area]{Primitive Heron triangles with a common perimeter and area}
\author{Vamshi Jandhyala}
\date{25 December 2026. Preprint v1; not peer reviewed}
\subjclass[2020]{11D25, 11G05, 11D72}
\keywords{Heron triangles, primitive triangles, equal perimeter and area, elliptic curves, primes in linear forms}

\begin{document}

\begin{abstract}
Bremner asked how many primitive Heron triangles can share a perimeter and an area; in 2006 he knew no four.
Write $H^*(P,A)$ for the number of triangles with coprime integer sides, perimeter $P$ and area $A$. We prove that
$H^*(P,A)\ge5$ for infinitely many pairs $(P,A)$, and that each of the values $1$, $2$ and $3$ is taken by
$H^*$ exactly, infinitely often. The first result comes from five rows of quadratic forms in six linear factors
that share one square condition, an elliptic quartic, together with a rational point on it at which all five
triangles become primitive after one common division. The second uses Green, Tao and Ziegler's theorem on primes
in linear forms to replace six primes in a finite example by new ones without creating new triangles. We also
show that along any one ray $A=rP^2/4$, $H^*$ is eventually at most $2^{\rho-1}$, where $\rho$ is the rank of an
elliptic curve attached to $r$, so unbounded counts, if they exist, must use infinitely many rays.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{Heron triangle} is a triangle with integer sides and rational, hence integral, area. It is
\emph{primitive} if its sides have no common factor greater than $1$. For a positive integer $P$ and a positive
integer $A$ let $H^*(P,A)$ be the number of primitive Heron triangles with perimeter $P$ and area $A$, counted up
to the order of the sides.

Without the word primitive the question is settled. Schinzel proved in 1996 that for every $k$ there are $k$
triples of positive integers with a common sum and a common product \cite{schinzel}; his triples come from
positive rational solutions of $x_1+x_2+x_3=x_1x_2x_3=6$, and a common denominator $\lambda$ turns them into
triples with sum $6\lambda$ and product $6\lambda^3$, that is, into $k$ Heron triangles with perimeter
$12\lambda$ and area $6\lambda^2$. (His primitive sets have coprime entries only taken all together.) Kramer
and Luca proved that infinitely many pairs of incongruent Heron triangles share an area and a semiperimeter and
asked how many can share them \cite{kl}; van Luijk proved by an elliptic K3 surface that the count is unbounded
\cite{vanluijk}, Bremner gave two-parameter families of any given size \cite{bremner}, and the author showed that every count occurs exactly, infinitely
often \cite{jheron}. For rational triangles up to similarity, Allen and coauthors study pairs made of an
isosceles triangle and a triangle with a given angle \cite{ablo}; there scaling is free. For primitive triangles Bremner wrote, at the end of \cite{bremner}:
\begin{quote}
We refine the question of Kramer and Luca by asking how many distinct primitive Heron triangles may be found
(those with sides having no non-trivial common divisor), with equal perimeter and area. It is straightforward to
find pairs with this property, and there is the triple $(75,146,169)$, $(91,125,174)$, $(104,111,175)$
(implicit in the table of van Luijk) with perimeter $390$ and area $5460$; but I am not aware of a quadruple of
such triangles.
\end{quote}
Quadruples and larger sets have since been found by computer. OEIS A385976 lists the least perimeter carried by
exactly $n$ primitive triangles for $n\le8$, beginning $12,70,98,2002,2842$ \cite{oeis}, and a long thread on the
emath forum \cite{emath} records many sets, among them one of size five at perimeter $10960562$. No infinite family
with four or more members seems to have been proved. A scaled family of non-primitive triangles does not help,
since dividing by the common factor changes the perimeter.

\begin{theorem}\label{thm:five}
There are infinitely many pairs $(P,A)$ with $H^*(P,A)\ge5$, with $P$ unbounded.
\end{theorem}

\begin{theorem}\label{thm:exact}
For each $k\in\{1,2,3\}$ there are infinitely many pairs $(P,A)$ with $H^*(P,A)=k$, with $P$ unbounded.
\end{theorem}

Every Heron triangle has even perimeter, so $H^*(P,A)=0$ for every odd $P$; the value $0$ is trivial. The value
$1$ also follows from \cite[Theorem~2]{jheron}: with $D_p$ the denominator defined there (from the $p$-th multiple
of a generator of $y^2=x^3-189x-999$), for an odd prime $p$ exactly two triangles have perimeter $12D_p$ and area
$6D_p^2$, a multiple of $(3,4,5)$ and a triangle at its least integral perimeter, and only the second is
primitive. The values $2$ and $3$ are new.

Neither theorem decides whether $H^*$ is unbounded. The last result says that a proof of unboundedness cannot stay
on one ray. Fix a rational $r$ with $0<r<1/\sqrt{27}$ and look only at pairs with $A=rP^2/4$. Put $c=r^2$ and let $\rho$ be the
rank of the Mordell--Weil group of
\begin{equation}\label{eq:Ec}
E_c\colon\ Y^2=X^3+X^2-72cX-64c-432c^2 .
\end{equation}

\begin{theorem}\label{thm:ray}
For all sufficiently large $P$ with $rP^2/4$ an integer, $H^*(P,rP^2/4)\le 2^{\rho-1}$ if $\rho\ge1$, and
$H^*(P,rP^2/4)=0$ if $\rho=0$. In particular $H^*$ is bounded on each ray.
\end{theorem}

The threshold on $P$ depends on $r$, and below it the bound can fail: at $r=60/343$, the ray of $(P,A)=(98,420)$,
the curve $E_c$ has rank $1$, while $H^*(98,420)=3$. So the theorem bounds $H^*$ only far out on each
ray: unbounded counts, if they exist, must use infinitely many rays, and nothing here says that the ranks must
grow.

The constructions start from one identity (Proposition~\ref{prop:three}), which gives three primitive triangles
with a common perimeter and area when $m$ is even. The rational form of this identity is in the work of Allen and
coauthors: up to scaling the three triangles are their $I(z_-)$, $I(z_+)$ and $T_0$ \cite[\S9.1]{ablo} with
$r=(t+v)/2w$ and $\delta=(v-t)/2w$, and their proof of the equal perimeters and areas uses only
$\delta^2+3r^2=1$, our $t^2+tv+v^2=w^2$ (their Theorem~9.1 states it on a one-parameter subfamily). What is added
here is the integral normalisation and the proof that every row is primitive (for $j=1$; for $j=2$ and odd $m$
the row $R_2$). Theorem~\ref{thm:exact}
builds on this family. Theorem~\ref{thm:five} uses a different family, found by pairing six linear forms into quadratic forms.

\section{Triangles as triples with a given sum and product}\label{sec:corr}

Let a triangle have sides $a,b,c$, semiperimeter $s$ and area $A$, and put $x=s-a$, $y=s-b$, $z=s-c$. Then
$x+y+z=s$ and, by Heron's formula, $A^2=sxyz$. If the sides are integers and $A$ is rational then the perimeter
is even, and $x,y,z$ and $A$ are integers. Indeed, put $u_1=2x$, $u_2=2y$, $u_3=2z$, integers with sum $P=2s$, so that
$(4A)^2=u_1u_2u_3(u_1+u_2+u_3)$ is an integer and hence $4A$ is an integer. If $P$ were odd then every $u_i$ would
be odd, so $u_i^2\equiv1\pmod8$, and $(u_1+u_2+u_3)^2\equiv1\pmod8$ gives $e:=u_1u_2+u_2u_3+u_3u_1\equiv3\pmod4$;
but $(4A)^2=u_1^2u_2u_3+u_1u_2^2u_3+u_1u_2u_3^2\equiv e\pmod8$, and no square is $3$ modulo $4$. So $P$ is even, the
$u_i$ are even,
$x,y,z$ are integers, and $A^2=sxyz$ makes the rational number $A$ an integer. Thus Heron triangles with perimeter $P=2s$ and area $A$ correspond, up to order,
to triples of positive integers with
\[
x+y+z=s,\qquad xyz=N:=A^2/s,
\]
the sides being $s-x,s-y,s-z$. We call such a triple a \emph{row} for $(s,N)$.

\begin{lemma}\label{lem:prim}
A row $(x,y,z)$ gives a primitive triangle if and only if no odd prime divides all of $x,y,z$ and $x,y,z$ are not
all of the same parity.
\end{lemma}

\begin{proof}
The sides add up to $2s$, so an odd prime dividing all three sides divides $s$ and hence each of $x=s-(s-x)$,
$y$, $z$; conversely an odd prime dividing $x,y,z$ divides $s$ and the sides. The side $s-x=y+z$ is even
exactly when $y\equiv z\pmod2$, so all three sides are even exactly when $x,y,z$ have the same parity.
\end{proof}

\section{Three triangles from one identity}\label{sec:three}

Let $m>n>0$ be coprime integers with $n$ odd and $3\nmid m-n$, and put
\[
t=m^2-n^2,\qquad v=n(2m+n),\qquad b=t+v=m(m+2n),\qquad w=m^2+mn+n^2 .
\]
Then $t^2+tv+v^2=w^2$ (expand). Since $n$ is coprime to $t$, $m+n$ is coprime to $2m+n$, and a common prime
of $m-n$ and $2m+n$ divides $3n$ and so is $3$, which is excluded, we have $\gcd(t,v)=1$; hence $t,v,b$ are
pairwise coprime. Modulo $t$, $v$ and $b$ the number $w^2$ is $v^2$, $t^2$ and $t^2$, so $\gcd(w,tvb)=1$.

\begin{proposition}\label{prop:three}
For $j\in\{1,2\}$ put $s=jw^2$ and $N=j^3(tvb/2)^2$, so that $P=2s$ and $A=j^2wtvb/2$. The triples
\begin{align*}
R_1&=j\,(v^2,\ tb/2,\ tb/2),\\
R_2&=j\,(t^2,\ vb/2,\ vb/2),\\
R_3&=j\,\bigl(tv,\ \tfrac12m^2(m-n)(2m+n),\ \tfrac12n(m+n)(m+2n)^2\bigr)
\end{align*}
have sum $s$ and product $N$, and they are distinct up to order. If $m$ is even, all three rows are integral for
$j=1$; if $m$ is odd, $R_1$ and $R_3$ are integral for $j=1$ and $R_2$ is integral for $j=2$. For $j=1$ every row
for $(s,N)$ gives a primitive triangle, and for $j=2$ and $m$ odd the row $R_2$ does.
\end{proposition}

\begin{proof}
The sums follow from $v^2+tb=t^2+vb=w^2$ and, for $R_3$, by expansion. The products of $R_1$ and $R_2$ are
$j^3(tvb/2)^2$ directly, and that of $R_3$ is $j^3\,tv\cdot tvb^2/4$ because
$m^2(m-n)(2m+n)\cdot n(m+n)(m+2n)^2=tvb^2$. (The last two entries of $R_3$ are $\frac{j}{2}(t^2+v^2\pm(t-v)w)$.)
The entries are positive, and as $t\ne v$ the repeated entries of $R_1$ and $R_2$ differ while neither of these
rows contains $jtv$, so the rows are distinct.

The number $tvb$ is even: if $m$ is even then $m$ and $m+2n$ are even and one of them is divisible by $4$, so
$8\mid b$; if $m$ is odd then $t=m^2-n^2\equiv0\pmod8$. This gives the integrality statements. For $j=1$,
$s=w^2$ is odd, $N$ is even and $\gcd(s,N)=1$ because $\gcd(w,tvb)=1$. An odd prime dividing all coordinates of a
row would divide $s$ and $N$; all coordinates even contradicts $s$ odd, and all odd contradicts $N$ even. By
Lemma~\ref{lem:prim} every row is primitive. For $j=2$ and $m$ odd, $R_2=(2t^2,vb,vb)$ with $v$ and $b$ odd, so
its coordinates do not all have the same parity, and an odd prime dividing all three divides $\gcd(t,vb)=1$.
\end{proof}

For example $(m,n)=(2,1)$ gives $(t,v,b,w)=(3,5,8,7)$ and, at $s=49$, the rows $(25,12,12)$, $(9,20,20)$ and
$(15,10,24)$: the triangles $(24,37,37)$, $(40,29,29)$ and $(34,39,25)$ with perimeter $98$ and area $420$, the
least perimeter at which three primitive Heron triangles share an area (a direct search, rerun in \texttt{verify/}).
This triple is on Henry's page of triangles with equal area and perimeter and was quoted on Mathematics Stack
Exchange in 2014 \cite{henry} and by Elkies on MathOverflow in 2021 \cite{elkies}. Mouli, Gandhi and Chavan
parametrised all rational pairs of isosceles triangles with equal perimeter and area, a family to which $R_1,R_2$
belong up to scaling, and showed that no three isosceles triangles share both \cite[Corollaries~1--2]{mgc}; the
emath thread \cite{emath} gives the integral form of the same classification.

\begin{remark}\label{rem:four}
For $m$ even and $j=1$, prescribing a fourth coordinate $x=4tv$ leaves $y+z=w^2-4tv$, $yz=tvb^2/16$, and
\[
4\bigl((w^2-4tv)^2-tvb^2/4\bigr)=(m^2-2mn-2n^2)^2\,(m^2-8mn-5n^2)(4m^2-2mn-5n^2).
\]
So $y,z$ are rational exactly when the right-hand side is a square, and then integers, as roots of a monic
quadratic with integer coefficients ($8\mid b$). A square value is a point on the quartic
$Y^2=(X^2-8X-5)(4X^2-2X-5)$ (rank $1$, with the point $(4/3,25/9)$). At $(m,n)=(4,3)$ the row is $(924,60,385)$ at
$s=1369$, the triangle $(445,984,1309)$, and with the three rows of Proposition~\ref{prop:three} it gives
$H^*(2738,170940)=4$. We do not develop this into an infinite family, since Theorem~\ref{thm:five} is
stronger.
\end{remark}

\section{Five triangles}\label{sec:five}

For integers $m,n$ put
\[
a=m+19n,\qquad b=5m+18n,\qquad c=50n-3m,\qquad d=19m-60n,
\]
\[
S=703703\,mn,\qquad N=117100714500\,mnabcd .
\]

\begin{lemma}\label{lem:rows}
Each of the five triples
\[
\begin{array}{lll}
(13167\,ma,& 38500\,nb,& 231\,cd),\\
(1386\,mb,& 36575\,nd,& 2310\,ac),\\
(3850\,mc,& 13167\,nd,& 2310\,ab),\\
(456533\,mn,& 450\,ad,& 570\,bc),\\
(69300\,mn,& 1155\,ad,& 1463\,bc)
\end{array}
\]
has sum $S$ and product $N$, as polynomials in $m,n$. For $60/19<m/n<50/3$ and $n>0$ all entries are positive.
Moreover $SN=(3379530\,mn)^2\cdot 7215\,abcd$.
\end{lemma}

\begin{proof}
In each sum the coefficients of $m^2$, $mn$, $n^2$ are $0$, $703703$, $0$; for the first row, for instance,
$13167(m^2+19mn)+38500(5mn+18n^2)+231(-57m^2+1130mn-3000n^2)=703703mn$. In each product the six linear factors
appear once and the three constants multiply to $117100714500$. The last identity is
$703703\cdot117100714500=3379530^2\cdot7215$. On the stated interval $m,n,a,b,c,d$ are all positive.
\end{proof}

So for $T=m/n$ in the interval, the five rows are rows for $(S,N)$ in the sense of Section~\ref{sec:corr} as soon
as $SN$ is a square, that is, as soon as $7215abcd$ is a square. This is one condition: a rational point on
\[
E\colon\ W^2=f(T)=7215\,(T+19)(5T+18)(50-3T)(19T-60).
\]
For a rational point with $T=m/n$ in lowest terms and $n>0$, the number $w=n^2W$ satisfies $w^2=7215abcd\in\Z$,
so $w\in\Z$, and the common area is $3379530\,mn\,|w|$ before any division.

The four roots of $f$ are distinct, so $E$ (the smooth projective model of this affine curve) has genus one; we
take $O=(-19,0)$ as origin.

\subsection*{A point at which all five rows are primitive after one division}
Let
\begin{align*}
m_0&=55129906250269197309115,\\
n_0&=3552340753025002787691,\\
w_0&=1750729549625150227918999841558425242540553711950 .
\end{align*}
We have $\gcd(m_0,n_0)=1$, $60/19<m_0/n_0<50/3$ and $w_0^2=7215\,a_0b_0c_0d_0$, so $B_0=(m_0/n_0,w_0/n_0^2)\in E(\Q)$.
For the $i$th row of Lemma~\ref{lem:rows} let $G_i(m,n)$ be the gcd of the three sides $S-x,S-y,S-z$, computed
from the polynomials. Exact evaluation gives
\[
\begin{array}{c|ccccc}
(m,n) & G_1 & G_2 & G_3 & G_4 & G_5\\\hline
(m_0,n_0) & 1155 & 1155 & 1155 & 1155 & 1155\\
(1,0) & 13167 & 6930 & 11550 & 8550 & 21945\\
(0,1) & 693000 & 2194500 & 790020 & 513000 & 1316700
\end{array}
\]
and the five rows at $(m_0,n_0)$ are distinct after sorting. Dividing every side by $g=1155$ gives five distinct
primitive triangles with perimeter
\[
P_0=238637827161665011563091542896568300869901542218
\]
and a common integral area (Section~\ref{sec:verify}).

\begin{lemma}\label{lem:order}
$B_0$ has infinite order in $E(\Q)$.
\end{lemma}

\begin{proof}
Modulo $31$ the roots of $f$ are $12,15,26,27$ and modulo $71$ they are $39,48,52,64$; the leading coefficient
$7215\cdot5\cdot(-3)\cdot19$ is a unit at both primes. So $E$ has good reduction at $31$ and $71$: the affine chart
is smooth since the roots stay simple, and the chart $U=1/T$, $V=W/T^2$ is $V^2=U^4f(1/U)$ with nonzero constant
term. At both primes $B_0$ reduces to a point with $W=0$ and $T$ a root of $f$; as $O=(-19,0)$ also has $W=0$, we
check directly that $B_0$ reduces to $O$ at $31$ and at $71$ ($m_0/n_0\equiv-19$ modulo both). Reduction at a good
prime $p$ is injective on torsion of order prime to $p$ \cite[VII.3.1]{aec}. A torsion point reducing to $O$ at $31$
therefore has order a power of $31$, and at $71$ a power of $71$, so it is $O$. But $B_0\ne O$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Let $\mathcal S$ be the set of primes dividing $2\cdot703703\cdot1155\cdot\prod_iG_i(1,0)G_i(0,1)$.

\emph{Primes outside $\mathcal S$.} Let $(m,n)$ be coprime and let $p\notin\mathcal S$ divide $G_i(m,n)$. The
three sides add up to $2S=2\cdot703703mn$, so $p$ divides $mn$, hence exactly one of $m,n$. If $p\mid n$, the
sides are congruent modulo $p$ to $m^2$ times their values at $(1,0)$, since they are quadratic forms; so $p$
divides $G_i(1,0)$, a contradiction, and similarly if $p\mid m$. So $G_i(m,n)$ has all its prime factors in
$\mathcal S$.

\emph{Primes in $\mathcal S$.} Let $p\in\mathcal S$ and $e=v_p(1155)$. If $m/n$ is close enough to $m_0/n_0$ in
$\Q_p$, then its reduced representative $(m,n)$ is congruent modulo $p^{e+1}$ to $\lambda(m_0,n_0)$ for a $p$-adic
unit $\lambda$ (use the chart $m/n$ if $p\nmid n_0$ and $n/m$ otherwise). Each side is then congruent modulo
$p^{e+1}$ to $\lambda^2$ times the seed side. So $p^e$ divides every side of every row and $p^{e+1}$ does not
divide all three, that is $v_p(G_i(m,n))=e$. Together with the previous paragraph, $G_i(m,n)=1155$ for all $i$.

\emph{The real place.} Near $m_0/n_0$ in $\R$ the ratio stays in $(60/19,50/3)$ and the five sorted rows,
divided by $n^2$, stay distinct, by continuity and the strict inequalities at the seed.

\emph{Approximation.} The group $K=E(\R)\times\prod_{p\in\mathcal S}E(\Q_p)$ is compact. The diagonal multiples
$iB_0$, $i\ge1$, have a convergent subsequence $i_1<i_2<\cdots$; thinning it, we may assume the gaps
$h_k=i_{k+1}-i_k$ strictly increase. Then $h_kB_0\to O$ in $K$, so the points $B_0+h_kB_0$ converge to $B_0$ in
$K$, and they are distinct by Lemma~\ref{lem:order}.

For each late point write $T=m/n$ in lowest terms with $n>0$. The five rows are positive and distinct, all their
side gcds equal $1155$, and dividing all sides by $1155$ gives five distinct primitive triangles with
$P=2S/1155$ and $A=3379530\,mn\,|w|/1155^2$. The area is an integer: $1155$ is odd and divides $2S$, so it
divides $S$ and every coordinate, and $A^2=(S/1155)(x/1155)(y/1155)(z/1155)$ is an integer. A value of $T$ comes
from at most two points of $E$, so infinitely many reduced fractions occur, $mn$ is unbounded, and so is $P$.
\end{proof}

\section{Exactly one, two or three}\label{sec:exact}

The idea is to start from a finite example of Proposition~\ref{prop:three} whose count is known exactly, and move
six of its prime factors to new primes congruent to the old ones modulo a large integer $M$. Every row for the new
pair then maps to a row for the old pair, so the count cannot grow.

\subsection*{The finite certificate}
Put $L(m,n)=(m-n,\ m+n,\ n,\ 2m+n,\ m,\ m+2n)$, so that $\prod_iL_i=tvb$. Two starting pairs are used:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{lll}
(m_0,n_0)=(34,21):& L=(13,\ 55,\ 21,\ 89,\ 34,\ 76),& c=(1,5,3,1,2,4),\ p=(13,11,7,89,17,19);\\
(m_0,n_0)=(33,19):& L=(14,\ 52,\ 19,\ 85,\ 33,\ 71),& c=(2,4,1,5,3,1),\ p=(7,13,19,17,11,71),
\end{array}
\]}
with $L_i=c_ip_i$. In each case the $p_i$ are distinct primes greater than $5$ and $\prod c_i=120$. Let
$(s_0,N_0)$ be the pair of Proposition~\ref{prop:three} at the starting pair and the indicated $j$; then
$N_0=3600\,j^3\prod p_i^2$. A complete enumeration of the rows, by running over the divisors $x\le s_0/3$ of
$N_0$ and solving the quadratic for $y,z$, gives:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{cccl}
(m_0,n_0,j) & s_0 & N_0 & \text{primitive rows}\\\hline
(34,21,1) & 5340721 & 2980957015468832400 & (511225,2414748,2414748),\\
 &&& (668746,1336335,3335640),\ (923780,923780,3493161)\\
(33,19,1) & 4313929 & 1897109495641760400 & (647955,1175720,2490254),\ (852852,852852,2608225)\\
(33,19,2) & 8627858 & 15176875965134083200 & (1059968,3783945,3783945)
\end{array}
\]}
So $H^*(2s_0,\sqrt{s_0N_0})$ is $3$, $2$ and $1$ in the three cases.

\subsection*{New primes}
Fix one case and let $M=30\cdot2^{70}$, so that $M>3N_0$ and $M>s_0$. For integers $u,v'$ put
\[
m=m_0+120Mu,\qquad n=n_0+120Mv',\qquad q_i=p_i+\frac{120M}{c_i}L_i(u,v')\quad(1\le i\le6),
\]
so that $L_i(m,n)=c_iq_i$ and $q_i\equiv p_i\pmod M$. We use the theorem of Green, Tao and Ziegler in the
following form \cite[Cor.~1.9]{gt}, \cite{gt2,gtz} (see \cite[Theorem~3.9]{sko} for this statement): if
$L_1,\dots,L_r\in\Z[x,y]$ are pairwise non-proportional linear forms, $c_1,\dots,c_r\in\Z$, for every prime $\ell$
some $(x,y)\in\Z^2$ has $\ell\nmid\prod(L_i(x,y)+c_i)$, and an open convex cone $K$ contains an integer point at
which every $L_i$ is positive, then infinitely many integer points of $K$ make every $L_i(x,y)+c_i$ prime.

We apply it to the six affine forms $q_i(u,v')$ on the cone $u>v'>0$. Their linear parts are nonzero multiples of
the pairwise non-proportional forms $L_i$, and they are positive at $(2,1)$. For $\ell\in\{2,3,5\}$ every linear
coefficient is divisible by $\ell$ (as $\ell\mid M$) and the constants $p_i$ are units, so $(0,0)$ works. For
$\ell\ge7$, $120M/c_i$ is a unit modulo $\ell$ and each $L_i$ has a coefficient $\pm1$, so each $q_i$ vanishes on
an affine line modulo $\ell$; the six lines cover at most $6\ell<\ell^2$ points. So infinitely many $(u,v')$ make all
six $q_i$ prime. The $q_i$ are distinct, being congruent to the distinct $p_i$ modulo $M$, and exceed $5$.

For such $(u,v')$ the pair $(m,n)$ satisfies the hypotheses of Section~\ref{sec:three}: $m>n>0$, $n$ is odd and
$m\equiv m_0\pmod M$, $3\nmid m-n$, and $\gcd(m,n)=1$ because $t=c_1c_2q_1q_2$ and $v=c_3c_4q_3q_4$ are coprime ($c_1c_2$
and $c_3c_4$ are $5$ and $3$, or $8$ and $5$). Proposition~\ref{prop:three} gives at least $3$, $2$ or $1$
primitive rows for $(s,N)=(jw^2,\ 3600\,j^3\prod q_i^2)$.

\subsection*{No new rows}
Every divisor of $N$ is uniquely $\delta\prod q_i^{e_i}$ with $\delta\mid3600j^3$ and $0\le e_i\le2$; let
$\phi(\delta\prod q_i^{e_i})=\delta\prod p_i^{e_i}$, a bijection onto the divisors of $N_0$. Let $(x,y,z)$ be a
row for $(s,N)$. The images $\phi(x),\phi(y),\phi(z)$ multiply to $N_0$, since exponents add, and
$\phi(x)\equiv x\pmod M$. As $m\equiv m_0$ and $n\equiv n_0$ modulo $M$, we have $s\equiv s_0\pmod M$, so
$\phi(x)+\phi(y)+\phi(z)\equiv s_0\pmod M$. Both this sum and $s_0$ lie in $(0,M)$, the sum being at most
$3N_0$, so the sum is $s_0$. Hence $\phi$ maps rows for $(s,N)$ to rows for $(s_0,N_0)$, injectively on
unordered rows since $\phi$ is a bijection of divisors. It preserves primitivity by Lemma~\ref{lem:prim}: an odd
prime divides all three coordinates before the substitution if and only if the corresponding prime divides all
three after it, and parities do not change since the $p_i$ and $q_i$ are odd. So $H^*$ at the new pair is at
most $3$, $2$ or $1$, and therefore equal to it. As $w\ge m$, the perimeters $2jw^2$ are unbounded. This proves
Theorem~\ref{thm:exact}.

\section{One ray at a time}\label{sec:ray}

Fix a rational $r>0$ and put $c=r^2$. For a triangle with semiperimeter $s$ and area $A=rs^2$ the row satisfies
$x+y+z=s$ and $xyz=cs^3$, so by the arithmetic--geometric mean inequality $c\le1/27$; equality would need $r^2=1/27$, which is impossible
for rational $r$. So $0<c<1/27$.

Let $e=xy+yz+zx$. The numbers $x/s,y/s,z/s$ are the roots of $T^3-T^2+(e/s^2)T-c$, whose discriminant is
$B^2-4B^3+18Bc-27c^2-4c$ with $B=e/s^2$. Setting
\[
X=-4e/s^2,\qquad Y=4(x-y)(y-z)(z-x)/s^3
\]
gives a point of the curve $E_c$ of \eqref{eq:Ec}. For fixed $s$ and $c$, $X$ determines the cubic and hence the
unordered triangle; reordering only changes the sign of $Y$. The cubic on the right of \eqref{eq:Ec} has positive
discriminant $256c(1-27c)^3$, so $E_c(\R)$ has two components, and since $-4/3\le X<0$ on triangle points while
the three real roots are two negative and one positive, triangle points lie on the bounded component. This is
the geometry behind Bremner's density remark \cite[Remark~3.3]{bremner}.

\begin{proof}[Proof of Theorem~\ref{thm:ray}]
Fix a global minimal Weierstrass model of $E_c$ with coordinate $X_0=\alpha X+\beta$ ($\alpha\ne0$). Choose
integers $b_p\ge0$, zero for all but finitely many $p$, such that for every integer $a>b_p$
\[
v_p(c)+3a>0,\qquad v_p(4\alpha)-2a<v_p(\beta),\qquad v_p(4\alpha)\le2b_p ;
\]
this is possible since $c$ and $4\alpha$ are $p$-adic units and $\beta$ is $p$-integral for almost all $p$.

Take a primitive triangle on the ray and a prime $p$ with $a=v_p(s)>b_p$. Then $p\mid xyz=cs^3$. If $p$ divided
$e$ then $p$ would divide $x+y+z$, $e$ and $xyz$, so $x\equiv y\equiv z\equiv0\pmod p$, which contradicts
primitivity by Lemma~\ref{lem:prim} (for $p=2$ use the parity condition there). So $v_p(e)=0$ and
$v_p(\alpha X)=v_p(4\alpha)-2a<v_p(\beta)$, whence $v_p(X_0)=v_p(4\alpha)-2a\le-2(a-b_p)$.

For each $s$ let $G_s\subseteq E_c(\Q)$ be the intersection, over primes $p$ with $a=v_p(s)>b_p$, of the
subgroups $\{O\}\cup\{R: v_p(X_0(R))\le-2(a-b_p)\}$ of the formal group filtration \cite[VII.2]{aec}. Every
primitive triangle point on the ray with semiperimeter $s$ lies in $G_s$.

Let $\hat h$ be the canonical height, normalised so that $|\hat h(R)-h(X_0(R))|$ is bounded on $E_c(\Q)\setminus
\{O\}$, where $h$ is the logarithmic height \cite[VIII.9]{aec}. A nonzero $R\in G_s$ has denominator of $X_0(R)$
divisible by $\prod_{p}p^{2\max(0,v_p(s)-b_p)}\ge s^2/\prod_pp^{2b_p}$, while a triangle point $U$ has
$X_0(U)=\beta-4\alpha e/s^2$ with $0<e\le s^2/3$. So for a constant $C$ depending only on $r$,
\[
\hat h(R)\ge2\log s-C\quad(R\in G_s\setminus\{O\}),\qquad \hat h(U)\le2\log s+C .
\]
When $2\log s>3C$, the group $G_s$ is torsion-free (a torsion point has height $0$). Choose one of the two points $\pm U$ for
each triangle. If the chosen points $U,V$ of two different triangles had $U\equiv V\pmod{2G_s}$, write $U-V=2D$ with $D\in G_s$ and $F=D+V$, so $U+V=2F$; then $D$ and
$F$ are nonzero, as $X(U)\ne X(V)$, and the parallelogram law gives
\[
4\log s-2C\le\hat h(D)+\hat h(F)=\tfrac12\bigl(\hat h(U)+\hat h(V)\bigr)\le2\log s+C,
\]
which fails for large $s$. (The choice of sign does not matter, as $-U\equiv U\pmod{2G_s}$.) By the
Mordell--Weil theorem $G_s$ is free of rank at most $\rho$, so $G_s/2G_s$ has at most $2^\rho$ elements; if
$\rho=0$ it is trivial and there are no triangle points, as $O$ is not one. Otherwise, the classes containing a
point of the bounded component form the non-identity coset of the index-two subgroup of points on the identity
component (the component map $G_s\to\Z/2$ is a homomorphism, onto as soon as one triangle exists), so at most
$2^{\rho-1}$ classes contain triangle points, each at most one.
\end{proof}

\section{Verification}\label{sec:verify}

Every finite statement above is checked by scripts that accompany the paper, in the folder
\texttt{heron-primitive-area-perimeter} of \url{https://github.com/jvvk/mathematics} (tag
\texttt{heron-primitive-area-perimeter-v1}) and on Zenodo, \doi{10.5281/zenodo.25630222}. The polynomial identities of
Proposition~\ref{prop:three}, Remark~\ref{rem:four} and Lemma~\ref{lem:rows}, the model \eqref{eq:Ec} and the seed
of Section~\ref{sec:five} (coprimality, interval, $w_0^2=7215a_0b_0c_0d_0$, the gcd table, distinctness, $P_0$
and the integrality of the area) are checked in exact arithmetic by two programs written separately, and the
polynomial identities, the square condition at the seed and the gcd values are also proved in Lean~4. The three
counts of Section~\ref{sec:exact} are computed by a divisor enumeration and confirmed by an independent scan
over all possible smallest coordinates. The reductions of $f$ modulo $31$ and $71$ are checked by machine, and
PARI/GP confirms independently that $B_0$ has infinite order (canonical height $48.66$ on a cubic model), that
the quartic of Remark~\ref{rem:four} has rank $1$, and that $E_c$ has rank $1$ at $r=60/343$. The
proofs of Theorems~\ref{thm:five}, \ref{thm:exact} and~\ref{thm:ray} beyond these finite facts rest on the cited
theorems and are not formalised.

\section*{Declaration of generative AI and AI-assisted technologies in the research and writing process}
The proofs of Proposition~\ref{prop:three}, Remark~\ref{rem:four} and Theorems~\ref{thm:five}, \ref{thm:exact}
and~\ref{thm:ray}, including the seed point of Section~\ref{sec:five}, were found by Codex (OpenAI) in two rounds
directed by the author. Claude (Anthropic; model Claude Opus~5.5) checked every step, re-derived the arguments,
wrote the independent verification programs and the Lean formalisation, carried out the literature search and drafted
the text. The author directed the work and takes responsibility for the content.

\end{document}